\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\usepackage{xurl}
\hypersetup{pdftitle={The matrix-multiplication spectrum of small tensors after omega = 9/4},
  pdfauthor={Dev Pratap Singh}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\widetilde R}
\newcommand{\Q}{\widetilde Q}
\makeatletter\let\rowinput\@@input\makeatother
\title{The matrix-multiplication spectrum of small tensors after $\omega=9/4$:\\[4pt]
\large matched ranks, square-zero radicals and certified conversion rates}
\author{Dev Pratap Singh}
\date{22 December 2026 \quad (revised 23 December 2026)}

\begin{document}
\maketitle

\begin{abstract}
How large a square matrix product can we extract from many copies of a fixed complex
tensor? We measure the rate $r$ by the base-two logarithm of the output side length per copy. For the
multiplication tensor of Strassen's null algebra $A_q=\mathbb C\oplus\mathbb C^q$, we prove
$r(A_q)=1/2+(\log_2 q)/4$ for $q\ge4$. This attains the upper bound given by Strassen's
subrank formula and requires no assumption on the matrix multiplication exponent.

Assuming the exact rectangular exponent formula, we construct families with arbitrarily
many distinct rates at fixed asymptotic rank, asymptotic subrank and ordered flattening
ranks. One pair in format $16\times8\times8$ has rates $(7+2\sqrt{10})/9$ and $3/2$.
Under the same assumption, a direct sum of rectangular products attains its full rate
by keeping just one composition of summands in each power. The optimal limiting
proportions are unique.

Assuming $\omega=9/4$, we transfer a lower bound for the $W$ tensor to the small
Coppersmith--Winograd tensors, obtaining $r(cw_q)\ge 0.427104823989094+(\log_2 q)/3$.
Under the same assumption, we give certified bounds covering all concise
$3\times3\times3$ tensors. The exact rate of $W$ remains open.
\end{abstract}

\section{How much matrix multiplication can a tensor supply?}
In the product $C_{ij}=\sum_k A_{ik}B_{kj}$, each index appears twice. The two inputs
share $k$, the first input and the output share $i$, and the second input and the output
share $j$. In a diagonal tensor, a single index appears in all three factors. How much
does this difference in the pattern of shared indices matter?

Consider two tensors of format $16\times8\times8$. The first has a four-valued index
shared by all three factors and two binary indices, each shared by a different pair.
The second uses only pairwise indices, of sizes $2,4,4$. Under the rectangular exponent
formula, both tensors have asymptotic rank 16 and asymptotic subrank 8. Yet the second
yields larger square products at exponential scale. Theorem~\ref{t:sep} gives the
calculation and a family in which the number of distinct rates grows without bound.

The example raises a second question. When can a tensor attain the upper bound on its
rate given by its asymptotic subrank? Section~\ref{sec:radical} answers this for a family
of algebras with square-zero radical. The key step is to keep track of which factor two
summands share. We use the same idea in Section~\ref{sec:laser} to transfer the bound
for $W$ to a family of tensors built from pairings.

We mark results that use the square exponent (S) or the rectangular formula (R), both
stated in Section~\ref{sec:rate}. A certified interval gives bounds under the indicated
hypotheses. Its endpoints need not be optimal. The orbit calculations in
Section~\ref{sec:orbits} are independent of both hypotheses.

\paragraph{Relation to earlier work.} Christandl, Vrana and Zuiddam~\cite{irr} study the cost
of converting one tensor into another via a diagonal. We use their relative exponents to
measure the efficiency of that route. Strassen's comparison theorem~\cite{str88,str91}
reduces the conversion problem to a minimization over spectral points. Singleton quantum
functionals~\cite{cvz} give useful upper bounds, and Vrana and Zuiddam~\cite{vz} give
interpolation results for the spectrum, including the case of full polynomial products.

For matrix multiplication, Zhou~\cite{zhou} determined the joint spectral values of the three
pairwise indices. The conversion law for tripartite shared labels~\cite{shared} includes the
rate of a diagonal times a rectangle. We use this formula both to separate the rates of
tensors with matching ranks and to find the optimal proportions of summands in a direct sum.

For the null algebras $A_q$ and for Strassen's tensor, obtained by dropping the unit term,
Strassen determined the range of spectral values~\cite[\S6, (6.14) and (6.19)]{str91}.
In particular, the asymptotic subrank is $2\sqrt q$ for $q\ge4$, and the asymptotic rank
is $q+1$. To compute a conversion rate one needs the values of the source and the target
at the \emph{same} spectral point. This is the additional comparison in
Theorem~\ref{t:radical}. Strassen used the truncated tensor in his original laser
construction~\cite{str87}.

Our lower bounds use the laser method of Coppersmith and Winograd~\cite{cw} and Le Gall's
entropy recursion~\cite{lg}. For generalized Coppersmith--Winograd tensors, Alman and
Vassilevska Williams~\cite[Theorem~7.1]{avw} establish a barrier for monomial methods.
Conner, Gesmundo, Landsberg and Ventura~\cite[Theorem~1.2]{cglv} show that the Kronecker
square of $cw_q$ has border rank $(q+2)^2$ for $q>2$. The unrestricted rate studied here
allows arbitrary powers and arbitrary local linear maps. Do\u{g}an, Lysikov, Sakabe and
Walter~\cite[Definition~4.3]{dlsw} study a related fractional value using six permutations
and auxiliary products.

We use OpenAI's shared-leg separation~\cite[Proposition~3.1 and Corollary~3.2]{upper}.
L\"u~\cite{lu} improves its copy count. Filmus~\cite{filmus} treats partially direct sums.
Li~\cite[Theorem~2.8]{li} gives the corresponding spectral inequality for semidirect sums, and
Do\u{g}an et al.~\cite[Lemmas~4.10 and 4.12]{dlsw} give a symmetrized form. Keeping one orientation
matters for the radical family. We recheck the $W$ certificate from our companion paper~\cite{w1}
and use it in the transfer argument below.

\section{The conversion rate and its spectral formula}\label{sec:rate}
All tensors are finite, nonzero and complex unless otherwise specified. All logarithms are to base two.
Products group corresponding legs. Write $D_d=\sum_{i=1}^d e_i^{\otimes3}$. Let $B_i(a)$ be a rank-$a$
pairing on the two legs other than $i$, with a fixed vector on leg $i$. Write $M(a,b,c)=B_1(a)B_2(b)B_3(c)$,
the rectangular matrix product up to naming the indices, and $M_N=M(N,N,N)$. Thus the first local rank is
$bc$. The logarithmic edge vector is $x=(\log a,\log b,\log c)$. The logarithmic cut vector is
$c(x)=(x_2+x_3,x_1+x_3,x_1+x_2)$.

The support in chosen bases consists of the triples with nonzero coefficient. A support is
\emph{tight} if each leg admits an injective integer labeling such that the three labels
sum to zero on every supported triple. A tensor is \emph{concise} if each flattening has
full row rank.

A local rank is the matrix rank of the flattening that separates one leg from the other two.
A restriction applies a linear map on each leg. Write $S\lesssim T$ if $S^{\otimes k}$ is
a restriction of $D_{2^{o(k)}}T^{\otimes k}$, rounding the diagonal size up. Allowing polynomial
degenerations gives the same comparison. For a fixed degeneration of degree $L$, interpolation
of its $j$th power uses at most $Lj+1$ copies. For asymptotic degenerations, first fix a block
and repeat it, padding the leftover positions by a diagonal of bounded size for that block.
Then let the block size grow. We define the rate by
\[
 r(T)=\sup\{(\log N)/n:M_N\lesssim T^{\otimes n},\ n,N\ge1\}.
\]
Thus $r(T)$ is the reciprocal of the relative exponent from $T$ to $M_2$ in~\cite{irr},
with $1/\infty=0$.

A spectral point $F$ assigns a nonnegative real number to each tensor. It is monotone
under restriction, additive on full direct sums, multiplicative on products and normalized
by $F(1)=1$. By Strassen's spectral theorem~\cite{str88,str91}, $S\lesssim T$ holds
exactly when $F(S)\le F(T)$ for every $F$ in the compact spectrum. The minimum and maximum
of $F(T)$ are the asymptotic subrank $\Q(T)$ and the asymptotic rank $\R(T)$, respectively.
These are the limits of the $k$th roots of subrank and rank on the $k$th power.
Write $q_T=\log\Q(T)$ and $a_T=\log\R(T)$.

The key point is that $F$ measures the source and the target simultaneously. For example,
the number $s$ below depends on the point at which we evaluate $T$.
\begin{proposition}[Spectral formula]\label{p:base}
Put $p_i=\log F(B_i(2))$ and $s=\sum_i p_i$. Then $0\le p_i\le1$, $2\le s\le\omega$, and
\[
 r(T)=\min_F\frac{\log F(T)}s,\qquad
 \frac{q_T}{\omega}\le r(T)\le\min\left\{\frac{a_T}{\omega},\frac{q_T}{2}\right\}.
\]
The rate is monotone for $\lesssim$, homogeneous on powers and superadditive on products. Equality in
product superadditivity holds precisely when the two tensors have a common minimizing point. Also
$2^{\omega r(T\oplus U)}\ge 2^{\omega r(T)}+2^{\omega r(U)}$.
\end{proposition}
\begin{proof}
A pairing of size two has rank two, so $1\le F(B_i(2))\le2$. Comparing $m^j$ with the
two adjacent powers of two and taking $j$th roots gives $F(B_i(m))=m^{p_i}$.
Hence $F(M_N)=N^s$. The maximum of $s$ is $\omega$. Its minimum is two, since the tight
support of $M_N$ admits uniform marginals and $\Q(M_N)=N^2$~\cite[Corollary~4.5]{cvz}.
Every singleton quantum functional attains this minimum~\cite{cvz}.

For $N=2^k$, spectral comparison gives $M_N\lesssim T^{\otimes n}$ exactly when
$k/n\le\log F(T)/s$ at every point. Taking the supremum over these rational rates gives
the minimum in the proposition. The same inequality bounds every other output size.
For the upper bounds, evaluate the ratio at a point maximizing $s$ and at one minimizing
$F(T)$. The assertions about products follow by adding the two ratios and using compactness.
For a sum use $F(T\oplus U)\ge2^{s r(T)}+2^{s r(U)}$ and the fact that the $\ell_s$ norm
decreases with $s$.
\end{proof}

For $a_T>0$ define the efficiency $e(T)=\omega r(T)/a_T$. It lies in $[q_T/a_T,1]$. Equivalently, it is the
optimal exponent divided by the exponent of the two-stage route through $T$ in~\cite{irr}. It equals one
exactly when $\log F(T)\ge s a_T/\omega$ for every $F$. In particular, every point maximizing $s$ must then
also maximize $F(T)$. If $q_T=a_T$, equality follows. The converse fails already for $M_2$ under $\omega>2$.

Efficient tensors are closed under products and full sums. To see this, combine Proposition~\ref{p:base}
with submultiplicativity and subadditivity of $\R$ (immediate from the maximum formula). In either case
$\R$ then attains the corresponding product or sum.

\paragraph{Exponent assumptions.}
We use (S) for the assertion that $\omega=9/4$ and that some point has
$p=(3/4,3/4,3/4)$~\cite{upper,lower}. We use (R) for the full rectangular
exponent formula~\cite{rect,abz}. For $u\ge v\ge w\ge0$ define
\begin{equation}\label{eq:rank}
 \Psi(u,v,w)=\begin{cases}u+v,& w(u+v)\le uv,\\
 (uv+uw+vw)^2/(4uvw),&w(u+v)>uv,\end{cases}
\end{equation}
and extend $\Psi$ by permutation. Assumption (R) states that
$\max_F p\cdot x=\Psi(x)$ for every nonnegative $x$. The upper bound appears
in Amanov, van den Berg and Zuiddam~\cite[Theorem~1.2]{abz}. Vassilevska
Williams~\cite[Theorem~1]{rect} gives the matching lower bound. The formula for integer
dimensions extends to real log dimensions by homogeneity and continuity. For positive
$u,v,w$ the second branch applies exactly when their reciprocals form a nondegenerate
triangle. Differentiating at $(1,1,1)$ shows that (R) implies (S).

Zhou~\cite[Theorem~4.19]{zhou} describes the entire region of attainable $p$.
For the argument below we need only its exposed points and its base triangle
$\{p\in[0,1]^3:s=2\}$. The singleton quantum functionals realize the base triangle
via $p_i=1-\theta_i$~\cite{cvz}. One can also apply~\cite[Theorem~1.6]{vz}
to the rectangular semiring and then use Strassen's extension theorem.

\section{One type suffices for a sum of rectangles}
For $x\in\mathbb R_{\ge0}^3$ and $h\ge0$ put
\[
 L(h,x)=\min_F (h+p\cdot x)/s.
\]
For integer dimensions and $h=\log d$, this is the rate of $D_d M(a,b,c)$.
Every three-party hypergraph tensor has this form. Each hyperedge supplies a diagonal
label shared by its incident parties. Multiply the sizes of labels shared by the same pair
and let $d$ be the product of the sizes of the three-party labels. One-site labels contribute
only fixed vectors. For a larger hypergraph the answer depends on the grouping into three
parties.

Under (R), the following inverse formula is the square-target case of the signed-deficit
law~\cite[Theorem~1.3]{shared}. In that theorem put the source equal to $B(h,x)$ and the
target equal to $B(0,\mathbf1)=M_2$. The condition for rate $t$ becomes
$h\ge\Psi(t\mathbf1-x)$. We include the short argument to isolate the part independent of (R).

\begin{lemma}[Inverse formula under (R)]\label{l:root}
Extend $\Psi$ to signed triples sorted $u\ge v\ge w$ by setting $\Psi=u+v$ when $w\le0$. Then $L(h,x)$ is
the unique root $t$ of
\begin{equation}\label{eq:inverse}
 \Psi(t\mathbf1-x)=h.
\end{equation}
In particular $r(M(a,b,c))=\tfrac12\min_i c_i(x)$, without (R). For $x_1\le x_2\le x_3$, the cut bound
$t_0=(h+x_1+x_2)/2$ is exact if and only if
\[
 t_0\le x_3+\sqrt{(x_3-x_1)(x_3-x_2)}.
\]
\end{lemma}
\begin{proof}
If $w\le0$, then $p\cdot(u,v,w)=p_1(u-w)+p_2(v-w)+sw\le u+v$, since
$p_i\le1$ and $s\ge2$. A flattening attains equality. If $w>0$ we use (R).
In either case the left side of \eqref{eq:inverse} equals $\max_F(st-p\cdot x)$.
It is strictly increasing in $t$, with slopes between two and $\omega$, and tends
to opposite infinities at the two ends of the real line. The largest $t$ for which
$st-p\cdot x\le h$ holds for every $F$ is exactly $L(h,x)$.

When $h=0$, the cut solution has nonpositive smallest deficit, so the first argument suffices.
For general $h$, the excess of the curved branch over $u+v$ is
$[w(u+v)-uv]^2/(4uvw)$. Substituting $t_0$ gives the stated test.
\end{proof}

\begin{theorem}[Matched cuts and endpoints]\label{t:sep}
For integers $m\ge1$ and $0\le j\le m$, the concise tight tensors
\[
 T_j=D_{2^{2(m-j)}} M(2^j,2^{m+j},2^{m+j})
\]
have ordered local ranks $(2^{4m},2^{3m},2^{3m})$ and $\Q(T_j)=2^{3m}$.
These equalities hold unconditionally. Under (R), every $T_j$ has $\R(T_j)=2^{4m}$.
The rates increase strictly until $j$ reaches $\lceil m/2\rceil$, then remain constant
at $3m/2$. Thus the family has $1+\lceil m/2\rceil$ distinct rates for the same
values of all five invariants. At $m=1$, assumption (R) gives
\[
 r(D_4 M(1,2,2))=\frac{7+2\sqrt{10}}9 < \frac32=r(M(2,4,4)).
\]
The value $r(M(2,4,4))=3/2$ is unconditional by Lemma~\ref{l:root}.
\end{theorem}
\begin{proof}
Products preserve tightness by placing the two sets of integer weights at different
digit scales. For the diagonal, take weights $(i,i,-2i)$. The local ranks multiply,
giving the three stated dimensions. The uniform distribution on the rectangle's support
has uniform marginals, so its log asymptotic subrank equals the smallest log cut size.
The diagonal adds $2(m-j)$ and brings the total to $3m$. For the asymptotic rank,
$2j\le m+j$, so \eqref{eq:rank} gives $2(m+j)$ before adding the diagonal contribution.

Put $h=2(m-j)$ and $z=t-j$. The inverse equation reads $\Psi(z,z-m,z-m)=h$. For $h\le m$ it gives
$2z-m=h$. For $h>m$ it gives
\[
 2z-m+\frac{(z-m)^2}{4z}=h,\qquad z>m.
\]
On this latter branch the derivative in $z$ exceeds two, so $j+z$ increases strictly with real $j<m/2$ and
is continuous at the junction. At $m=1$, $j=0$ the equation becomes the quadratic $9z^2-14z+1=0$, and only
its larger root exceeds one.

To see where the strict inequality comes from, test $t=3/2$ for the first tensor.
The deficit vector is $(3/2,1/2,1/2)$ and the diagonal supplies two bits.
The symmetric point assigns the vector a value of $15/8$, and every point with $s=2$
assigns it at most $2$. The curved branch, however, gives $\Psi(3/2,1/2,1/2)=49/24>2$.
\end{proof}

For a direct sum, a word in the summands records one choice per copy. Its \emph{type}
is the vector of counts of the summands. Keeping only words of one type can discard most
of the direct sum. We now show how to choose that type without losing any asymptotic rate.
\begin{theorem}[One-type formula, conditional on (R)]\label{t:sum}
Let $A=\bigoplus_{i=1}^k M(a_i,b_i,c_i)$ with log edge vectors $x_i$. For Shannon entropy $H$ in bits,
\begin{equation}\label{eq:type}
 r(A)=\max_{\pi\in\Delta_k} L\left(H(\pi),\sum_i\pi_i x_i\right).
\end{equation}
The maximizing distribution is unique. Thus restricting powers to one composition of the summands, chosen
as a function of the power, loses no exponential rate.
\end{theorem}
\begin{proof}
Let $K$ be the convex hull of the compact set of attainable $p$, and set $g(p)=\log\sum_i 2^{p\cdot x_i}$.
By additivity, $\log F(A)=g(p)$. Minimize $g(p)/s$ on $K$, with minimizer $p^*$ and value $t$.
We have $t\le r(A)$, with equality if $p^*$ is attainable. The Gibbs law
$\pi_i=2^{p^*\cdot x_i-g(p^*)}$ gives $\nabla g(p^*)=\bar x=\sum_i\pi_i x_i$. Since the convex function
$g-ts$ has a minimum at $p^*$ over $K$, the point $p^*$ maximizes the linear functional with normal
$y=t\mathbf1-\bar x$ on $K$. Its value is $H(\pi)$.

It remains to justify minimizing over the convex hull. A linear functional has the
same maximum on $K$ as on the attainable set. We show that we can choose an attainable
minimizer of the ratio as well. For $k=1$ this follows from Lemma~\ref{l:root}.
For $k>1$ we have $H(\pi)>0$. We distinguish three cases.
\begin{itemize}
\item If $\min y<0$, equality in the signed support estimate of Lemma~\ref{l:root} forces $s=2$. The
whole base triangle is attainable.
\item Suppose $\min y=0$. If two coordinates are positive, the corresponding prices
are both one. Raising the third coordinate slightly leaves $\Psi$ unchanged, so the
third price is zero. If only one coordinate is positive, its price is one. Since
$\Psi(1,\epsilon,\epsilon)=(1+\epsilon/2)^2$ for small $\epsilon>0$, the right
derivative at zero bounds the sum of the other two prices by one. In both cases $s=2$.
\item If $y$ is strictly positive, the support function is differentiable. The two branches agree to
first order by the squared excess in Lemma~\ref{l:root}, and the curved formula is symmetric, so ties in
the sorting cause no kink. Testing both signs of each coordinate perturbation shows that every maximizer
equals the gradient. Compactness gives an attainable maximizer.
\end{itemize}
So $p^*$ is attainable in all cases. This also follows directly from Zhou's description of
the attainable region as a convex set~\cite[Theorem~4.19]{zhou}.

For any $p$ and any distribution $\nu$, nonnegativity of relative entropy gives
$g(p)\ge H(\nu)+p\cdot\sum_i\nu_i x_i$. Equality holds only for the corresponding
Gibbs distribution. Evaluating at $p^*$ bounds the right side of \eqref{eq:type}
by $t$ and forces $\nu=\pi$ if equality holds. Conversely, $p\cdot y\le H(\pi)$
gives $H(\pi)+p\cdot\bar x\ge ts$ for all $p\in K$, so $\pi$ attains $t$.

Finally, in $A^{\otimes n}$ keep precisely the words of one composition with $\sum_i n_i=n$ and
$|n_i-n\pi_i|<1$, obtained by rounding up the largest fractional parts. Their full sum is a
diagonal of size $n!/\prod n_i!$ times the rectangle with log edges
$\sum n_i x_i$. Stirling's formula and continuity of the minimum defining $L$ give \eqref{eq:type} per copy.
\end{proof}

\begin{corollary}[Balance and efficiency]\label{c:balance}
Let $Z=\sum_i(a_i b_i c_i)^{3/4}$ and $\lambda_i=(a_i b_i c_i)^{3/4}/Z$. If $\sum_i\lambda_i x_i$ has equal
coordinates, then $r(A)=\log Z/\omega$ under (S). The converse holds under (R).
Also under (R), whenever $a_A>0$ we have $e(A)=1$ if and only if $\R(A)=Z$.
\end{corollary}
\begin{proof}
The symmetric point gives the upper bound. For a balanced mean the Gibbs lower bound
divided by $s$ is the common coordinate plus $H(\lambda)/s$, minimized at $s=\omega$.
Conversely, if the bound is attained then the symmetric point minimizes $g(p)/s$.
Near $y=\mathbf1$ the points $p(y)=\nabla\Psi(y)$ are attainable.
At $\mathbf1$ the Hessian of $\Psi$ has diagonal entries $1/2$ and off-diagonal entries
$-1/4$, so its image is $\mathbf1^\perp$. In these tangent directions $s$ is stationary.
Stationarity of the ratio therefore forces $\nabla g=\sum_i\lambda_i x_i$ to have equal
coordinates. If $\R(A)=Z$, then $g$ has a maximum at the symmetric point and the same
argument gives balance, hence efficiency. Conversely, efficiency forces every maximizer
of $s$ to maximize $F(A)$ by Proposition~\ref{p:base}.
\end{proof}

\paragraph{Applications (conditional on (R) unless stated).}
\begin{itemize}
\item For one rectangle with a diagonal, Corollary~\ref{c:balance} shows that efficiency is one precisely
for equal edge sizes, excluding the unit.
\item For any sum of squares $\bigoplus_i M_{n_i}$ the spectral evaluation is $\sum_i n_i^s$, which is
maximized at $s=\omega$. The rate is $\log(\sum_i n_i^\omega)/\omega$ by the decreasing-norm inequality.
This case needs only (S). By the Wedderburn decomposition, multiplication in $\mathbb C[G]$ has this rate,
with $n_i$ the irreducible degrees.
\item A cyclically invariant multiset of rectangles is balanced, so it attains the symmetric rate
$\log Z/\omega$ under (S) alone. Efficiency can still be strictly below one. For
$A=\bigoplus_i B_i(b)$ the flattening rank $1+2b$ exceeds $3b^{3/4}$ for every $b\ge3$.
Each summand alone has rate zero.
\item Similarly $B_1(2)B_2(2)$ has rate $1/2$, which shows that product superadditivity can be strict.
\end{itemize}

\section{Algebras with square-zero radical}\label{sec:radical}
In $A_q$ one has $(a,u)(b,v)=(ab,av+bu)$ for scalars $a,b$ and vectors $u,v\in\mathbb C^q$.
The two vector terms share the output space. The argument also works when their output
spaces overlap only partially, so we state it in that generality.

Let $X=\langle x_0\rangle\oplus X'$ and $Y=\langle y_0\rangle\oplus Y'$, with bases $x_i,y_i$ of the primed
spaces indexed by $1\le i\le q$. In a third space take two lists $(u_i)$ and $(v_i)$. Each list is
linearly independent, but the intersection of their spans is arbitrary. Allow any $w$, including zero. Set
\[
 U=x_0 y_0 w+\sum_{i=1}^q(x_i y_0 u_i+x_0 y_i v_i).
\]
Products of vectors in this display mean simple tensors. In particular, $u_i=v_i=e_i$ and $w=e_0$ give
multiplication in the unital algebra $A_q=\mathbb C\oplus\mathbb C^q$ with square-zero radical. This is
Strassen's $(q+1)$-dimensional null algebra~\cite[\S6]{str91}. Dropping $w$ in this common-image case gives
Strassen's tensor, the ``truncated null algebra'' of~\cite[\S6]{str91}.

\begin{theorem}[Exact rate for two pairings sharing a leg]\label{t:radical}
For $q\ge4$,
\[
 r(U)=\tfrac12+\tfrac14\log q \qquad\text{and}\qquad \Q(U)=2\sqrt q.
\]
For $q>4$ every minimizing point has $(p_1,p_2,p_3)=(1/2,1/2,1)$. For multiplication in $A_q$,
$\R=\underline{R}=q+1$, where $\underline R$ denotes border rank. Under (S), the efficiency of $A_q$ is
strictly below one and tends to $9/16$.
\end{theorem}

\begin{remark}[Relation to Strassen's calculation]\label{r:strassen}
For $A_q$ and its truncation, Strassen determined the interval of spectral values and the
minimizing support functional with weights $(1/2,1/2,0)$~\cite[\S6, (6.14) and (6.19)]{str91}.
In particular, $\Q=2\sqrt q$ for $q\ge4$, so Proposition~\ref{p:base} immediately gives
$r\le\tfrac12\log\Q=\tfrac12+\tfrac14\log q$. We prove the reverse inequality using the
shared-leg estimate~\cite{upper} and identify the minimizing prices for $q>4$.
The rate and subrank formulas use neither (R) nor (S). We include the subrank argument
because it applies to arbitrary $w$ and arbitrary overlap of the two spans.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{t:radical}]
Give $x_0,y_0$ weight one and all other basis vectors weight zero. Taking the terms
of least weight removes $x_0y_0w$. The two surviving summands occupy disjoint subspaces
on the first two legs and may overlap on the third. The shared-leg inequality
of~\cite[Corollary~3.2]{upper} gives, for every spectral point and every $0\le t\le1$,
\begin{equation}\label{eq:rad}
 \log F(U)\ge p_3 H_2(t)+(t p_2+(1-t)p_1)\log q,
\end{equation}
where $H_2$ denotes binary entropy.

For clarity we recall the finite ingredient~\cite[Proposition~3.1]{upper}. For $M$ matched sectors
sharing leg three, $5M$ full copies degenerate to the full sum of the sectors, each multiplied by
$B_3(M)$. Label the sectors by $h$ and the slots by $a,b,g$, all in $\{1,\ldots,M\}$.
Index the copies by $r$ modulo $5M$. Copy the shared coordinate into
slots $g$ with phases $\zeta^{2rg}$. Copy the two independent coordinates into slots $a,b$ with phases
$\zeta^{r(a-h)}$ and $\zeta^{r(-b-h)}/(5M)$ respectively, for a primitive $5M$th root of unity $\zeta$.
Summing over copies enforces $a-b+2(g-h)=0$, since the absolute value of the left side is below $5M$. The
weights $g^2$, $ha-h^2$ and $-hb$ sum to $(g-h)^2$ on these terms. Their minimum selects
$g=h$, which forces $a=b$.

Apply this to the sectors of a power of length $n$ with exactly $nt$ first choices, so
$M=\binom n{nt}$. The independent legs both see the sector word. Thus
$5M F(U)^n\ge M^{1+p_3}q^{n(tp_2+(1-t)p_1)}$. Cancel $M$, take logarithms and divide by $n$.
The cost $(\log 5)/n$ vanishes. Use Stirling's formula for rational $t$ and then continuity.
This proves \eqref{eq:rad}. Compare the symmetrized version in~\cite[Lemmas~4.10 and 4.12]{dlsw}.

Put $b=(\log q)/2\ge1$. Taking $t=1/2$ in \eqref{eq:rad} gives
\[
 \frac{\log F(U)}s\ge b+(1-b)\frac{p_3}s\ge\frac{1+b}{2},
\]
because $p_3\le1$ and $s\ge2$. For the upper bound take the quantum functional with
singleton weights $(1/2,1/2,0)$~\cite{cvz}. It has $s=2$. Its logarithm is at most the
maximum weighted sum of marginal entropies on the support~\cite[Theorems~3.30 and 3.34]{cvz}.
For any distribution on this support let $a_i$ be the probability of a nonzero index on
leg $i=1,2$. Each term has at most one such index, so $a_1+a_2\le1$. The corresponding
entropies are at most $H_2(a_i)+a_i\log q$. Their average is at most $1+b$, which gives
the matching upper bound. The same estimates give $\log\Q(U)=1+b$ since $s\ge2$ everywhere.

If $b>1$, equality in the lower bound forces $p_3=1$ and $s=2$. The right side of
\eqref{eq:rad} must then attain its maximum at $t=1/2$. Setting its derivative to zero
gives $p_1=p_2$.

For $A_q$, perturb the relations to $e_i e_j=\delta_{ij}\epsilon e_i$ on the radical basis while keeping the
unit. For $\epsilon\ne0$, the elements $e_i/\epsilon$ and $1-\sum_i e_i/\epsilon$ are orthogonal
idempotents, so the limiting multiplication has border rank at most $q+1$. The unit gives full flattening
rank, which proves both rank assertions. Under (S), strict inefficiency follows because
$\log(q+1)-(9/4)(1/2+(\log q)/4)$ is positive at $q=4$ ($5^4>2^9$) and increasing thereafter. The limit
follows by dividing by $\log q$.
\end{proof}

\paragraph{Why the threshold is four.} The coefficient $p_3$ in \eqref{eq:rad} records the
shared output leg. Its contribution after division by $s$ is governed by $1-b$.
This vanishes at $q=4$ and changes sign below four. Consequently the same argument
does not give the exact rate for $A_2$ or $A_3$.

\section{Certificates from support and block entropy}\label{sec:laser}
\paragraph{Bounds from a support.}
Write $P_i$ for the marginals of a law on a support $S$. For tight supports, Strassen's
theorem~\cite[Proposition~5.4]{str91}, in the form~\cite[Corollary~4.5]{cvz}, gives
$q_T=\max_P\min_i H(P_i)$. Thus any such $P$ gives a lower bound on the rate after division by $\omega$.
Upper bounds come from the singleton quantum functionals, which are spectral with $s=2$ and whose
logarithm is at most $\max_P\sum_i\theta_i H(P_i)$ in the given basis~\cite[Theorems~3.30 and 3.34]{cvz}.
For any probability vector $\theta$, choose positive probability vectors $m_i$ on the
three alphabets. Bounding each marginal entropy by its cross entropy against $m_i$
leaves a linear function of $P$. Its maximum occurs at a single word, giving
\begin{equation}\label{eq:dual}
 r(T)\le\tfrac12\max_{u\in S}\sum_{i=1}^3-\theta_i\log m_i(u_i).
\end{equation}
For the computation we take rational $\theta$ and use the marginals of a rational law
for the $m_i$. This gives a verifiable bound without solving an optimization problem.

\subsection{A pointwise form of the laser calculation}
Let $C$ denote cyclic permutation of the legs and define
\[
 b_F(T)=\sum_{j=0}^2\frac{\log F(C^jT)}{3s}.
\]
This quantity is additive on products. If $T$ is invariant under cyclic permutation
up to local isomorphism, $b_F(T)=\log F(T)/s$.

Split each leg into a direct sum of subspaces. Write $T_u$ for the block indexed by
$u=(u_1,u_2,u_3)$ and assume that the support of the nonzero blocks is tight.
Given a distribution $P$ on this support, choose $Q$ of maximum entropy among all
distributions with the same marginals. Put
\[
 G(P)=\tfrac13\sum_i H(P_i)-H(Q)+H(P).
\]
\begin{lemma}[Le Gall's laser bound at a spectral point]\label{l:hash}
For rational $P$,
\[
 b_F(T)\ge G(P)/s+\sum_{u}P(u)b_F(T_u),\qquad G(P)\ge0.
\]
\end{lemma}
\begin{proof}
We apply the hashing argument of Coppersmith and Winograd~\cite{cw} in the form
used by Le Gall~\cite[Theorem~4.1]{lg}. We give the extraction step explicitly because
Theorem~\ref{t:transfer} changes the estimates on the final blocks while leaving the
entropy penalty unchanged.

Any two labels determine the third. Thus $H(Q)$ is at most the sum of the two smallest
marginal entropies. Since $H(P)$ is at least the largest, $G(P)\ge0$.

\emph{Setting up the hypergraph.} Use $n$ copies of each cyclic orientation, with $nP$ integral. In each
third of the word retain the prescribed marginal types, rotated with that third, and view the surviving
block triples as a three-partite hypergraph. By multinomial counting, each part has size
$V=2^{n\sum H(P_i)+O(\log n)}$. There are $E=2^{3nH(P)+O(\log n)}$ desired triples of the three prescribed
joint types. The actual total $A$ satisfies $A\le 2^{3nH(Q)+O(\log n)}$, by summing over polynomially
many types. After the restriction to these type classes, every vertex has
degree $A/V$ by permutation symmetry within thirds. Two distinct edges share at most one vertex.

\emph{Hashing.} Fix an integer $K>12$ larger than every absolute difference of labels
on the same leg. Bertrand's postulate gives a prime $\ell$ between $KA/V$ and $2KA/V$.
Since $A/V\ge1$, the prime is odd and exceeds all those differences.
Over $\mathbb F_\ell$ take independent uniform intercepts $\alpha,\beta$ and a uniform vector $v$ of length
$3n$. Hash the label strings $X,Y,Z$ to
\[
 \alpha+v\cdot X,\quad \beta+v\cdot Y,\quad (\alpha+\beta+v\cdot(D-Z))/2,
\]
where $D$ is the string of constant totals. Retain the vertices whose hash lies in a set
$\mathcal S\subseteq\mathbb F_\ell$ with no nonconstant three-term progressions and of size
$\ell^{1-o(1)}$.

For completeness, here is such a set. Take $d=\lfloor\sqrt{\log\ell}\rfloor$, radix $2m'$ with
$m'=\lfloor(\ell/3)^{1/d}/2\rfloor$, and digits $0,\ldots,m'-1$. The largest class of strings with a common
squared norm has at least $m'^d/(dm'^2+1)$ strings. No carries or wraparound occur, and strict convexity
excludes nonconstant midpoints. For bounded primes use a singleton. In all cases
$|\mathcal S|/\ell=2^{-o(n)}$, since $\log\ell=O(n)$.

\emph{Isolating edges.} On an edge the last hash is the average of the first two, so it survives with
probability $|\mathcal S|/\ell^2$. Conditional on survival, $v$ is still uniform, because of the
intercepts. For any other edge sharing a vertex, survival forces a nonzero difference of strings to pair to
zero with $v$, which has probability $1/\ell$. There are at most $3A/V$ neighbors. The union bound
therefore gives conditional isolation probability at least $1-3A/(V\ell)\ge 1-3/K$.
By expectation, some choice leaves at least
$(1-3/K)E|\mathcal S|/\ell^2\ge 2^{3nG(P)-o(n)}$ isolated desired edges, using $\ell\le 2KA/V$.

\emph{Comparing prices.} Restrict to the vertices of these edges. The result is a full direct sum in which
every summand has log price $3ns\sum_u P(u)b_F(T_u)$. Compare prices with the source and divide by $3ns$.
\end{proof}

\paragraph{Computing the bound.}
We can replace $G(P)/s$ by $G(P)/(9/4)$ whenever $\omega\le9/4$, since $G(P)\ge0$
and $s\le\omega$. Under (S) we record the score in units of $\omega b_F$.
Each node then contributes $G(P)$ and a pairing of length $l$ contributes
$\tfrac34\log l$.
\begin{itemize}
\item \emph{Top level.} For a symmetric tensor with homogeneous labels summing to $D$, group its $m$th
power by total labels $t$ of sum $mD$, and use the lemma on all these triples.
\item \emph{Interior blocks.} Split the positions in half. For a block with totals $t$,
the first-half totals $u$ determine the second-half totals $t-u$. Use the lemma on these
choices of $u$, adding the two half scores for each choice. Every nonnegative triple of
the prescribed sum occurs in our examples, since $mD$ tokens can be divided into $m$
groups of $D$. At a split we also require $u\le t$ componentwise. The first-half totals
index disjoint subspaces on each leg.
\item \emph{Normalization.} Divide the top score by $m\omega$. The bound holds at every
spectral point, so we can permute a triple before computing its score.
\end{itemize}
The following leaves specify the recursion completely.

\begin{itemize}
\item Write $cw_q=\sum_{i=1}^q(0ii+i0i+ii0)$ and $CW_q=cw_q+00*+0*0+*00$ for $*=q+1$, in word notation. Big
$CW_q$ has labels $0,1,2$ with multiplicities $1,q,1$ and total two. If one total is zero, the block is a
pairing of length $[z^b](1+qz+z^2)^m$, where $b$ is the second total. Indeed, each sequence on the second
leg uniquely determines the third, with the same multiplicities. These edges include every base block.
\item Multiplication $P_k$ in $\mathbb C[x]/x^k$ has support $i+j+l=k-1$ after reversing the output. Each
base component is scalar. The same pairing argument gives the length $[z^b](1+z+\cdots+z^{k-1})^m$. In
particular $P_3=CW_1$ and $P_2=W=100+010+001$.
\item In $W^{\otimes2}$, grouping by Hamming weight gives the support of $CW_2$, with an exchange pairing
on every weight-one edge. A common congruence over $\mathbb C$ makes all of them the identity, so
$W^{\otimes2}\cong CW_2$~\cite{w1}. Multiplication modulo $(x^2,y^2)$ is this grouped square.
\end{itemize}

\begin{theorem}[Pairing transfer, conditional on (S)]\label{t:transfer}
Let $w_*$ be any rate witness for $W$ obtained by this recursion on $CW_2^{\otimes m}$, dividing by
$2m\omega$. Consider a tensor with one scalar sector and one $q$-space in each leg, supported on exactly the
three blocks that have a single scalar sector, each block a nonsingular pairing. If the tensor is
cyclically invariant up to local isomorphism, then
\[
 r(T)\ge w_*+\tfrac13\log q.
\]
In particular this holds for $cw_q$, and by restriction for $CW_q$. With the certificate of~\cite{w1}
(Le Gall's recursion on $CW_2^{\otimes8}=W^{\otimes16}$) we may take $w_*=0.427104823989094$, giving
$r(cw_q)\ge0.427104823989094+(\log q)/3$.
\end{theorem}
\begin{proof}
Group $2m$ positions by the counts of the scalar sector in each leg. The sums and splits are exactly those
for $m$ copies of $CW_2$.

Consider a block with counts $(0,b,2m-b)$. The first leg is shared. The other two legs see complementary
choices of $b$ positions, which gives $M=\binom{2m}b$ matched sectors, and the sector spaces on legs two
and three are distinct for distinct choices. In each sector $T_S$, normalize every nonsingular pairing to
the identity by a change of basis on its non-shared leg only. Such a change is block-diagonal over the
sectors, so the shared leg is untouched and no simultaneous diagonalization is needed. Thus
$T_S\cong B_2(q^b)B_3(q^{2m-b})$, with log price $(b p_2+(2m-b)p_3)\log q$.

Corollary~3.2 of~\cite{upper}, with the uniform law on the $M$ sectors, gives
$\log F(\text{block})\ge p_1\log M+\log F(T_S)$. The constant cost of separation
disappears as in the proof of Theorem~\ref{t:radical}. Apply this inequality in the
three cyclic orientations, moving the shared leg with each permutation. Averaging
and dividing by $s$ gives
\[
 b_F(\text{block})\ge \tfrac13\log\binom{2m}b+\tfrac{2m}3\log q.
\]
The first term is the contribution of the corresponding $CW_2$ block, since $(1+2z+z^2)^m=(1+z)^{2m}$. At every interior split the
additive constants from the halves sum to the parent constant, and the penalty and the marginals are
unchanged. Apply Lemma~\ref{l:hash} with the same witnesses, then divide by $2m$. At the root, cyclic
invariance identifies $b_F$ with the desired ratio. The tensor $cw_q$ satisfies the hypotheses.
Deleting the label $*$ on every leg of $CW_q$ restricts it to $cw_q$, so monotonicity gives the
same lower bound for $CW_q$.
\end{proof}

\paragraph{Consequences under (S).}
\begin{itemize}
\item \emph{Upper bound for $cw_q$.} In $cw_q$ the average mass on the scalar sector is $1/3$.
Concavity of entropy in the uniform quantum bound gives $r\le H_2(1/3)/2+(\log q)/3$. Thus the certified
interval width before rounding is at most $H_2(1/3)/2-w_*$, independently of $q$.
\item \emph{Upper bound for $CW_q$.} Use weights proportional to $1,t,t^2$ per individual basis label of
the three degrees in \eqref{eq:dual}. This gives $[\log(1+qt+t^2)-(2/3)\log t]/2$, with
$t=(\sqrt{q^2+32}-q)/8$ making the mean degree $2/3$.
\item \emph{Efficiencies.} Both families have rate $(\log q)/3+O(1)$ (take $t=1/q$ for $CW_q$). Their rank
logarithms are $\log q+o(1)$, by the cuts and the next construction. It follows that both efficiencies tend to $3/4$.
\end{itemize}

\paragraph{Border rank.} For $CW_q$, take $q+1$ vectors $v_i$ in the middle space with $\sum v_i=0$
and $\sum v_i v_i^t=I$ (the columns of an orthonormal row basis perpendicular to the all-ones vector). In
$\sum_i(e_0+\epsilon v_i)^{\otimes3}-(q+1)(e_0-\epsilon^2 e_* /(q+1))^{\otimes3}$, the coefficient of
$\epsilon^2$ is $CW_q$ and the lower coefficients vanish. Conciseness gives border rank and asymptotic
rank $q+2$. For $P_k$, deform the modulus to $\prod_{j=1}^k(x-j\epsilon)$. Reduction of monomials in the
power basis varies polynomially, and evaluation splits the nonzero fibers. Conciseness gives both ranks
equal to $k$.

\paragraph{How to check a certificate.} At each node the certificate supplies a rational
distribution $P$ and positive rational factors defining $Q(u)\propto\prod_i f_i(u_i)$.
The checker reconstructs the support and verifies positivity, normalization and exact
equality of the three pairs of marginals. Since $\log Q$ is a sum of functions of the
individual labels, any compatible distribution $R$ satisfies
$\mathbb E_R\log Q=\mathbb E_Q\log Q$. Hence $H(Q)-H(R)=D(R\Vert Q)\ge0$.
This proves that $Q$ maximizes entropy and gives the penalty $D(P\Vert Q)$ directly.

The search follows the stationary equations, but the bound uses only the feasibility
of the resulting distributions. For $P_6$ the search stalled at the split $(1,6,13)$,
so we used the uniform distribution there. The largest powers tested were eight for
$CW_q$, four for $P_4,P_5,P_6$ and two for $P_7,P_8$.
For $W$ the score lies strictly between $0.427104823989094$ and $0.427105$.
Rounding up to the second number would overstate the certified lower bound.

\section{Reading the catalogue}
\paragraph{The binary cube.} Up to local isomorphism, the nonzero $2\times2\times2$
tensors are a pure tensor, a pairing in one of three orientations, $D_2$ and $W$.
If one local rank is one, the problem reduces to a matrix. Otherwise the first slices
span a pencil. If the determinant vanished identically, two independent rank-one
generators would share a row or column factor, contradicting conciseness.
Normalize an invertible slice to $I$ and put the other in Jordan form. Distinct
eigenvalues give $D_2$. A nontrivial Jordan block gives $W$ after subtracting a multiple
of $I$ and relabeling. All these types are tight. The pure tensor and the three pairings
have rate zero, $D_2$ has rate $1/\omega$, and Table~\ref{tab:laser} bounds $r(W)$.
For the zero tensor the catalogue records zero by convention and leaves efficiency undefined.

\begin{proposition}[Format and border-rank bounds]\label{p:extreme}
In any nonzero format of minimum dimension $d$, the maximum rate lies in $[\log d/\omega,\log d/2]$. If $d$
is a square, the upper endpoint is attained, allowing unused dimensions. At fixed border rank $b\ge1$,
allowing arbitrary formats, the minimum rate is $0$ and the maximum is $\log b/\omega$. In the concise
binary cube the minimum is $r(W)$ and the maximum is $1/\omega$.
\end{proposition}
\begin{proof}
The smallest flattening bounds the rate from above. Embedding $D_d$ gives the lower
bound, and embedding $M_{\sqrt d}$ gives equality at the upper endpoint when $d$ is
a square. At fixed border rank, interpolation bounds asymptotic rank by $b$, and
$B_1(b)$ and $D_b$ realize the two extremes. In the binary cube both concise types have
border rank two, by the construction for $P_2$ and the rank of $D_2$.
\end{proof}

If unused dimensions are allowed, a pure tensor always gives the minimum rate zero.
For concise tensors with every local rank at least two, $r(W)$ is a universal lower
bound. To see this, consider the associated trilinear polynomial. Any factorization
would split its three multidegrees between disjoint groups of variables, forcing a
rank-one cut. The polynomial is therefore irreducible. On its zero set each partial
gradient is nonzero on a nonempty open set, since a nonzero derivative has lower
degree. Choose a point common to all three open sets. On each leg restrict to the
span of this point's component and a direction with nonzero derivative. The constant
term vanishes, and rescaling the linear terms gives $W$ as a degeneration.

\paragraph{How to read Table~\ref{tab:orbit}.} The rows refer to the representatives of
Section~\ref{sec:orbits}. The entries marked \emph{tight} and \emph{quantum} use
Section~\ref{sec:laser}. A face consists of the terms of minimum total weight for three
integer labelings. The checker verifies each face in \texttt{compute/support\_cert.json}
term by term. The named target specifies only the support. When the incidence matrix
has full row rank, Proposition~\ref{prop:orbtight} normalizes all coefficients.
For the six-word type, relabel to $V\cup W'$ and normalize to $aV+bW'$
with $ab\ne0$. These terms are cyclic and have three nonsingular two-dimensional pairings, distinguished by
the position of label zero. This proves the ``six'' bound by Theorem~\ref{t:transfer}, including S4. S3 and
the M3 rows admit the diagonal, the latter by weights $(-2,1,1)$ on label two of the three legs and zero
elsewhere.

The special cases are N08 ($1\oplus W$), N10 ($P_3$), N14 ($A_2$) and S4.
For N08 use the sum bound of Proposition~\ref{p:base}. N10 uses the recursion for $P_3$.
N14 uses the tight support of $A_2=\mathbb C[x,y]/(x,y)^2$. More generally, for $A_q$
assign each radical index a distinct positive weight, using the same weights on both
inputs, zero on the unit and the opposite weights on the output. For $q<4$ we also
use $r\ge(\log q)/2$ from \eqref{eq:rad} at $t=1/2$. The bounds apply throughout each
family even when the coefficients vary.

\paragraph{Consequences under (S).} The cover puts the infimum of the rate on the concise ternary
cube in $[0.6329275870,\log(3)/\omega]$ and its supremum in $[0.7604381573,\log(3)/2]$.
The diagonal maximizes the rate at border rank three. A six-word tensor at each of border ranks
four and five beats it. Both exact extrema on the full cube remain open.

\begin{table}[p]\centering\small\setlength{\tabcolsep}{4pt}
\caption{Certified bounds under (S) for the complete concise ternary cover. BR is border rank. All numbers
are log-side bits per source copy. A zero gap means a proved formula, even when its directed decimal
endpoints differ.}\label{tab:orbit}
\begin{tabular}{lccrrrll}\toprule
ID & BR & Tight & Lower & Upper & Gap & Lower rule & Upper rule\\\midrule
\rowinput{compute/orbit-rows.tex}
\bottomrule\end{tabular}

\medskip\begin{minipage}{.94\linewidth}\small
\textbf{Numerical certification for Tables~\ref{tab:orbit}--\ref{tab:examples}.}
All proof inputs are integers or rational strings. The checker uses Python fractions and 256-bit
Arb enclosures via \texttt{python-flint}. It bisects \eqref{eq:inverse} on dyadic data for 80
steps using exact rational signs, verifies the bracket and checks the radical expression in
Theorem~\ref{t:sep} for $m=1$. It evaluates logarithms, powers and witness expressions by ball
arithmetic. The lower endpoint is rounded down and the upper endpoint up to ten decimal places.
For open rows the gap is the difference of the printed endpoints. Exact rows have mathematical
gap zero. Blank CSV fields carry no assertion. The catalogue contains 102 exact entries
(including the zero convention) and 73 intervals. A tensor may appear more than once to exhibit
different constructions. The gaps measure the distance between certified bounds.
\end{minipage}
\end{table}
\begin{table}[p]\centering\small
\caption{Laser bounds under (S). The rows labeled tr$k$ refer to $P_k$, and dual2 is
the grouped square of $W$. The prefixes little and CW distinguish $cw_q$ from $CW_q$.
Pair transfer uses Theorem~\ref{t:transfer}.}\label{tab:laser}
\begin{tabular}{lrrrll}\toprule
ID & Lower & Upper & Gap & Lower rule & Upper rule\\\midrule
\rowinput{compute/laser-rows.tex}
\bottomrule\end{tabular}
\end{table}
\begin{table}[p]\centering\small\setlength{\tabcolsep}{4pt}
\caption{Selected exact formulas and certified enclosures. The first nine rows use (R). The radical rows
A4 through A64 require neither (R) nor (S). Other displayed bounds use (S). The catalogue also includes
the sorted rectangles with sides at most five.}\label{tab:examples}
\begin{tabular}{lrrrll}\toprule
ID & Lower & Upper & Gap & Lower rule & Upper rule\\\midrule
\rowinput{compute/examples-rows.tex}
\bottomrule\end{tabular}

\medskip\begin{minipage}{.94\linewidth}\footnotesize
For example, T4j1 denotes $T_1$ at scale four in Theorem~\ref{t:sep}. In order, the GHZ rows have
$(x;h)=(0,1,1;1),(0,0,1;3),(1,1,1;1),(1,2,3;6)$. A$q$ denotes the algebra $A_q$ with radical dimension $q$. The
grp prefix denotes the group algebra, with D8 the dihedral group of order eight. The wire rows sum all
three orientations. G$d$w$j$ is a Dicke tensor with three groups of $d-1$ bits and $j$ excitations.

\medskip
\textbf{Grouped Dicke tensors.} Group the qubits into three sets of sizes $d_k-1$.
In a Dicke tensor of weight $j$, the three local weights satisfy $i_1+i_2+i_3=j$ and
$0\le i_k<d_k$. On each leg the sums over words of fixed weight are linearly independent,
so they serve as basis vectors. The grouped tensor is the sum over all such triples.

For equal group sizes $d-1$ we tabulate up to four bits per group, omitting the pure case.
Complementing all bits exchanges $j$ and $3(d-1)-j$. For $j<d$, discarding unused labels
gives $P_{j+1}$, so weight one recovers $W$. For $d=j=3$ the support is $V+W'+111$
in the notation of Section~\ref{sec:orbits}. Relabeling gives M22e with all coefficients
one. In the remaining cases we use the uniform distribution and its marginal dual.
Every rate here refers to the specified grouping.
\end{minipage}
\end{table}

\paragraph{Groups in Table~\ref{tab:examples}.} To recover the irreducible degrees, count
conjugacy classes and linear characters. For $S_3,D_8,Q_8,A_4,S_4,A_5$ these pairs are
$(3,2),(5,4),(5,4),(4,3),(5,2),(5,1)$, respectively, by cycle types or the group
presentations. Removing the constants from the permutation representations of $S_4$ and
$A_5$ gives representations of degrees three and four, respectively. Double transitivity
makes each irreducible. The remaining degrees are at
least two and are determined by the sum of squares. For a group algebra, the simple blocks have asymptotic
subranks $n_i^2$, where $n_i$ are the irreducible degrees. Their sum is the group order. Superadditivity of the spectral minimum
and the flattening bound therefore give equality.

\clearpage
\section{A complete cover of the ternary cube}\label{sec:orbits}

For a $3\times3\times3$ tensor, conciseness means that each flattening has rank three.
We work over $\mathbb C$ and allow independent changes of basis and permutations of
the factors. A single row can represent a continuous family, even after quotienting by
scalars. Our aim is to give bounds valid throughout each row.

Write $ijk$ for $e_i\otimes e_j\otimes e_k$, with $0\le i,j,k\le2$. A list of words
denotes their sum. Put
\[
 U=000+111+222,\quad V=012+120+201,\quad W'=021+210+102.
\]
The four nonzero semisimple families, with their parameter domains, are
\begin{align*}
 \mathrm{S1}:&\quad aU+bV+cW', && abc\ne0,\quad (a^3+b^3+c^3)^3\ne(3abc)^3;\\
 \mathrm{S2}:&\quad aU+bV, &&ab(a^3+b^3)\ne0;\\
 \mathrm{S3}:&\quad aU, &&a\ne0;\\
 \mathrm{S4}:&\quad a(V-W'), &&a\ne0.
\end{align*}
For a mixed row $\mathrm Mij$, add the words indicated in Table~\ref{tab:orbforms} to $\mathrm Si$, with the
same domain. For a nilpotent row N, use just the words shown. There is no cancellation between the two
parts. Append \texttt{e} to S1, S2, M21 and M22 when two of the displayed parameters have equal cubes, and
\texttt{f} otherwise. For example, M22e is $aU+bV+021$ with $a^3=b^3\ne0$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{ll@{\qquad}ll}
\toprule
Row & Nilpotent tensor & Row & Addition to semisimple part\\\midrule
N01 & 012 021 102 111 120 200 & M21 & 021 102\\
N02 & 012 021 102 110 111 200 & M22 & 021\\
N03 & 002 011 020 101 112 200 & M31 & 012 021 102 120\\
N04 & 002 011 101 110 220 & M32 & 012 021 102\\
N05 & 002 020 021 110 201 & M34 & 012 021\\
N06 & 002 011 101 120 210 & M35 & 012 120\\
N07 & 002 011 020 101 210 & M37 & 012\\
N08 & 002 020 111 200 & M41 & 002 020 111 200\\
N10 & 002 011 020 101 110 200 & M42 & 002 011 020 101 110 200\\
N11 & 002 020 101 210 & M43 & 000 111\\
N14 & 002 010 021 100 201 & M44 & 001 010 100\\
 & & M45 & 000\\\bottomrule
\end{tabular}
\caption{Concise nilpotent and mixed representatives, using the numbering
of~\cite[Tables~1, 3--5]{orbDGM}. Each word in the table has coefficient one.}\label{tab:orbforms}
\end{table}

\begin{proposition}\label{prop:orbcover}
These 31 strata cover all concise complex $3\times3\times3$ tensors. The border rank
is three for S3, N08, N10 and N14. It is five for the four \texttt{f} strata, S4 and
M41 through M45. Every other stratum has border rank four.
\end{proposition}
\begin{proof}
\emph{Coverage.} We use Nurmiev's classification~\cite{orbN} in the corrected form of Di Trani, de Graaf and
Marrani~\cite[Theorem~1.1, \S\S6.1, 7.1 and 8.1]{orbDGM}. They classify under $\mathrm{SL}_3^3$ via the
Jordan decomposition $s+n$ in the graded Lie algebra of type $E_6$. The list still covers after enlarging
the group.
\begin{itemize}
\item For $s=0$, their Table~1 gives the left half of Table~\ref{tab:orbforms}, after dropping zero and the
rows missing a label in some factor (9, 12, 13, 15--24).
\item For $s\ne0$, their four families give S1--S4. The first family permits no nonzero $n$. Their
Tables~3 and 5 give the additions for the second and fourth families.
\item For the third family, use their Table~4 rather than the original Table~2 of~\cite{orbN}. The 16
nonzero choices for fixed $s$ occur in permutation groups of sizes $3,6,3,2,2$, with first representatives
M31, M32, M34, M35 and M37. The diagonal part is fixed by all these permutations.
\end{itemize}
This yields $11+4+12$ rows before the four splits.

Each retained flattening has a nonzero three-column minor throughout its parameter domain. For a direct
check, form a $3\times9$ matrix for each choice of row index, indexing its columns by the other pair. In
each case at least one of the $\binom93$ determinants is a nonzero constant times a monomial in the active
parameters. This finite test, and the polynomial checks below, are included in
\texttt{compute/check\_supports.py}. The source of the full list is~\cite{orbDGM}. Buczy\'nski and
Landsberg~\cite[\S6]{orbBL} classify the locus of border rank at most three. Chen and Friedland~\cite{orbCF}
study the rank of the six-factor product of two three-qubit W states, a problem different from both this
classification and the grouped Kronecker square.

\emph{Border-rank test.} We give the argument for Strassen's degree-nine hypersurface in this format. For
first-factor slices $X,Y,Z$ set
\[
 K=\begin{pmatrix}0&Z&-Y\\-Z&0&X\\Y&-X&0\end{pmatrix}.
\]
A simple tensor gives a Kronecker product of a skew matrix of rank two with a rank-one matrix. Thus
$\operatorname{rank}K\le 2r$ on the closure of sums of $r$ simple tensors. We recall a short justification
that $\det K=0$ suffices for border rank at most four here.

The closure of sums of four simple tensors is irreducible. At the summands $000,111,222$ and
$(e_0+e_1+e_2)^{\otimes3}$, the differential of the sum parametrization has rank 26. The first three tangent
spaces span the 21 words having a repeated label. On the remaining six words, the last tangent space
consists of the additive functions $x_i+y_j+z_k$, which have rank five. Indeed,
fixing one coordinate pairs opposite signs, and the pairs connect all six words.
Thus the alternating sum is the only row relation. Adding $012$ as a fifth summand
gives full rank 27, so all border ranks are at most five. The fourth secant cone is a
hypersurface, since $\det K$ is nonzero on S4 by the formula below.

Its irreducible equation divides $\det K$ and has degree at least five. Indeed, polarizing any form of
degree at most four that vanishes on this cone, and evaluating at simple tensors, gives zero, and these
evaluations span. The equation and the quotient are $\mathrm{SL}_3^3$-invariant. The hypersurface is
stable, this group has no nontrivial characters, and $K$ is the exterior multiplication map on the first
factor tensored with the slice maps, up to sign and basis choices. The center forces invariant degrees to
be multiples of three, so the only possible nonconstant quotient has degree three. No such invariant
exists. In the polarization, the only invariant trilinear form on each three-space is a multiple of the
volume form (by diagonal and elementary matrices), and three alternating factors give an alternating
rather than a symmetric form. Hence the quotient is constant.

Substitution in $K$ gives
\[
\det K=\begin{cases}
 (a^3-b^3)(a^3-c^3)(b^3-c^3)&\mathrm{S1},\\
 a^3b^3(a^3-b^3)&\mathrm{S2},\mathrm{M21},\mathrm{M22},\\
 -2a^9&\mathrm{S4},\mathrm{M41}\text{ through }\mathrm{M45},\\
 0&\text{otherwise}.
\end{cases}
\]
To exclude border rank three on the remaining rows of border rank four, the following $7\times7$ minors
suffice. Read each digit as a zero-based index.
\[
\begin{array}{c|cc|c}
 &\text{rows}&\text{columns}&\text{minor}\\\hline
 \mathrm{S1}&0123456&0123457&ab^2c(c^3-a^3)\\
 \mathrm{S2},\mathrm{M21},\mathrm{M22}&0123456&1234578&a^4b^3\\
 \mathrm{M31},\mathrm{M32}&0123567&1235678&-a^6\\
 \mathrm{M34},\mathrm{M35},\mathrm{M37}&1234567&1235678&-a^6
\end{array}
\]
In S1 the three cubes cannot all coincide. Shifting the second and third labels by $+1$ and $-1$ modulo
three cycles $U,V,W'$, so we may take $a^3\ne c^3$. For N01--N07 and N11, row reduction gives maximum
$K$-ranks over the choices of slicing factor of $8,8,8,8,7,8,7,7$, respectively. Finally, S3, N08, N10 and
N14 correspond, in order, to forms 39, 38, 37 and 36 of~\cite[Table~1]{orbBL}.
To see this, interchange labels 1 and 2 in all factors of N08 and in the last factor
of N14. Conciseness gives the matching lower bound three.
\end{proof}

\subsection{Tight supports and their coefficients}
A support is tight when there are three injective integer labelings, one on each alphabet, whose sum
vanishes on every word. A tensor is tight if some bases give it a tight support.

\begin{proposition}\label{prop:orbtight}
Up to independent label permutations and factor permutations, there are 15 concise tight support types.
In order of size, and then by lexicographically least sorted image, representatives are the supports of
\begin{gather*}
 \mathrm{S3},\ \mathrm{N08},\ \mathrm{M37},\ \mathrm{N11},\ \mathrm{N14},\ \mathrm{M34},\ \mathrm{N07},\ \mathrm{N04},\\
 \mathrm{N06},\ \mathrm{M35},\ \mathrm{N10},\ \mathrm{M32},\ \mathrm{N01},\ \mathrm{S2},\ \mathrm{M22}.
\end{gather*}
S4 has the S2 type, and M45 has the M22 type. These rows, including both suffixes when present, cover all
tight tensors with arbitrary nonzero coefficients on their supports. No other row becomes tight in a
different basis.
\end{proposition}
\begin{proof}
Ordering labels by increasing weight makes the support an antichain in $\{0,1,2\}^3$ with the product
order. Such a support never repeats a pair of coordinates. Consequently, distinct slices in any direction
have disjoint supports, so conciseness is equivalent to using every label on every axis.

\emph{Earlier classifications.} Conner et al.~\cite[proof of Theorem~1.9]{cglvw}
enumerate 144 maximal antichains, 80 concise. Conner et al.~\cite[\S5.2, Proposition~5.2]{cglv}
give nine unextendable support representatives under full relabelling and discuss their
coefficients. We include all concise sub-supports and identify them in the orbit catalogue.

\emph{Enumeration.} Start with $S=\varnothing$ and $L=\{0,1,2\}^3$ in lexicographic order.
The program \texttt{compute/check\_supports.py} records $S$ whenever every label occurs.
For each $x\in L$ it recurses on
\[
 (S\cup\{x\},\ \{y\in L:y>_{\rm lex}x,\ x\not\le_{\rm prod}y\}).
\]
This visits each antichain once, since its increasing sequence gives exactly one path. For each output take
the least sorted image under the permutations above. To reproduce the count, one can fix the first two label
permutations for each factor order and assign the last labels in order of first appearance, since the
first two coordinates never repeat as a pair. The 259 outputs reduce to 15 images, with counts $1,3,6,4,1$
at sizes $3,4,5,6,7$. Independently, taking all \emph{concise subsets} of zero sets of
injective labelings with values in $[-8,8]$ gives the same 15 classes. To repeat this test,
sort each label triple and subtract its minimum, leaving $(0,u_i,v_i)$ with
$1\le u_i<v_i\le16$. Enumerate level sets at each integer from $\sum_i v_i-24$ to $24$,
the possible negatives of the sums of the three minima. Keeping only full concise level
sets gives 13 classes. M35 and M32 need proper subsets. Indeed the total weights of $U,V,W'$
coincide since each uses every label once per axis. The M35 equations force weight zero
on $201$, and the M32 equations force weight zero on $210$.

\emph{Integer weights.} For each image let $B$ have one row per word and one column per axis-label pair,
with a one at the three incidences and zeros elsewhere. Integer weights exist precisely when no
within-axis difference vanishes identically on $\ker_{\mathbb Q}B$. Indeed, for a basis $v_0,\ldots,v_{d-1}$
of the kernel, test $\sum_{j=0}^{d-1}t^jv_j$ for $1\le t\le9(d-1)+1$.
The nine nonzero difference polynomials have at most $9(d-1)$ roots in total,
so some test point works. Clearing denominators gives integer weights.
All 15 images pass and match the displayed representatives in order. Row reduction
gives full row rank for the first 13 and one row relation for each of the last two.

\emph{Coefficients.} When $B$ has full row rank, diagonal basis changes realize any
choice of nonzero coefficients. Take complex logarithms of the desired ratios, solve
the linear system with matrix $B$ and exponentiate.
For the last two types use $U,V$, with an optional extra $021$. The sole relation equates the sums of the
three rows from $U$ and the three from $V$, so the ratio of the coefficient products on $U$ and $V$ is the
only obstruction. Match it by $a^3/b^3$, setting the extra coefficient to one when present. The same
logarithm argument works after adjusting one logarithm by an integral multiple of $2\pi i$ to satisfy the
relation exactly. For ratio $-1$, take $b=-a$ and cycle $U,V,W'$ as above. This
sends $021$ to $000$ and gives S4 or M45. Every other ratio gives S2 or M22.

\emph{Why the remaining rows cannot be tight.} We have reduced every tight tensor to
one of the listed rows. We still need to rule out equivalence between a listed row
and an omitted one. Di Trani, de Graaf and Marrani classify tensors up to
$\mathrm{SL}_3^3$ and describe the factor permutations in Tables~1 and~4 and
Remarks~7.5 and~8.2 of~\cite{orbDGM}. A general linear change of basis acts by a
scalar times an $\mathrm{SL}_3^3$ transformation. Nonzero multiples of a nilpotent
lie in its orbit by the homogeneous $\mathfrak{sl}_2$-triple of~\cite[\S6.1]{orbDGM}.

Scaling and factor permutations preserve the Jordan decomposition. They also preserve
the semisimple family, since the four families have distinct stabilizer dimensions
$0,2,4,8$~\cite[\S7.1]{orbDGM}. Within each family, the flattening ranks of the
nilpotent part $n$ distinguish the relevant additions. M21 has ranks $(2,2,2)$,
whereas M22 has $(1,1,1)$. M31 has sorted ranks $(2,3,3)$ and all other additions
in the third family have smaller rank sum. M41--M44 each have a rank above one,
whereas M45 has ranks $(1,1,1)$. The zero addition has all three ranks zero.
These distinctions suffice even when the parameters are not unique.
\end{proof}

\section{Comparison with earlier results and open questions}

\paragraph{Direct sums.}
The direct-sum formula in~\cite{sumrank} maximizes spectral values to compute
asymptotic rank. Theorem~1.1 of~\cite{shared} gives conversion rates between sums of
shared-label tensors, including the square target considered here. In its coordinates
$a$, set $p_i=\sum_{j\ne i}a_j$. For a sum of rectangles and target $M_2$ its objective
then becomes $g(p)/s$, the ratio in the proof of Theorem~\ref{t:sum}.
Our result identifies the unique limiting proportions of a single type that attains
this rate. The equal-cut examples in~\cite[Theorem~1.2]{shared} compare a source with
a target. Theorem~\ref{t:sep} fixes the target and constructs arbitrarily many source
rates with matching flattening ranks, asymptotic rank and asymptotic subrank.

\paragraph{The radical and pairing families.}
For the null algebra, Strassen's computation of the asymptotic subrank~\cite[\S6]{str91}
gives the upper bound in Theorem~\ref{t:radical}. The shared-leg argument supplies the
matching lower bound.

For $cw_q$, the classical laser extraction gives $H_2(1/3)/\omega+(\log q)/3$
under (S). See Tomar~\cite[Remark~7.2 and Section~8]{tomar} for the corresponding
rank bound. Theorem~\ref{t:transfer} replaces the constant $H_2(1/3)/\omega$ by
the larger certified value $w_*$. For $W$ itself a larger lower bound, $r(W)\ge0.4426$, follows
from the certified $W$ seed in OpenAI's proof of $\omega<2.258$~\cite{oai258}; see~\cite[Section~7]{w1}.
Wang~\cite{wangcw} computes the asymptotic subrank
of the same three invertible pairings and gives asymmetric lower bounds on asymptotic
rank. Wang~\cite{wangtrip} also uses a sixteen-position construction for balanced
tripartitions. Here we use the $W$ witness to extract square products from a fixed source.

\paragraph{Open questions.}
Does $r(W)$ equal $1/\omega$? By Proposition~\ref{p:base} this is equivalent to
$\log F(W)\ge s/\omega$ at every spectral point. A single point violating the inequality
would show strict inefficiency. Knowing the range of $F(W)$ alone does not settle
the question, since $s$ varies with $F$.

The exact rates of $A_2$ and $A_3$ and the extremizers in the concise ternary cube
also remain open here. The catalogue reports the strongest bounds among the
certificates tested for each row. Better certificates may narrow the intervals.

\paragraph{Reproducing the tables.} The
\href{https://github.com/DevSingh05/tensor-geometry/tree/spectrum-v1/papers/02-small-tensor-spectrum/compute}{computation directory at tag \texttt{spectrum-v1}}
contains the rational certificates and the scripts that generated the tables.
With the dependencies listed there installed, run \texttt{python -I verify.py}
in that directory. The verifier runs \texttt{check\_supports.py} and
\texttt{catalogue.py} offline, then checks the regenerated files against
\texttt{SHA256SUMS}.

\paragraph{Acknowledgements.}
I used GPT-6.3 Astra and Claude for computations and drafting, and Codex to check the
literature, verify calculations and edit this revision.

{\small\raggedright

}
\end{document}